\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Potential Games, Congestion Games, and Braess's Paradox in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 28, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{PotentialGames.lean}, namespace \texttt{PotentialGames}, 2{,}391 lines, 108{,}379 bytes) of the foundational theory of finite potential games, congestion games, and Braess's paradox. Built solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, no \texttt{unsafe} code, and no custom axioms---the formalization establishes six integrated layers: (i)~a quotient construction of exact rational numbers $\mathbb{Q}$ (\texttt{Q}) as a linearly ordered field with decidable equality and order, together with finite summation over $\mathrm{Fin}\,n$ (\texttt{finSum}); (ii)~finite normal-form games (\texttt{Game}) over arbitrary finite nonempty strategy spaces with pure Nash equilibria (\texttt{IsPureNash}), best responses (\texttt{IsBestResponse}), strict unilateral improvement dynamics (\texttt{ImpPath}), explicit profile enumeration (\texttt{allProfiles}), a pigeonhole equivalence between the Finite Improvement Property (\texttt{HasFIP}) and acyclicity (\texttt{NoImprovementCycle}), and existence of pure Nash equilibria under \texttt{HasFIP}; (iii)~the Monderer--Shapley hierarchy of exact, ordinal, and generalized ordinal potential games, uniqueness of exact potentials up to an additive constant, equilibrium existence via potential maximization, and the equivalence $\mathrm{HasFIP}(G) \leftrightarrow \mathrm{HasGenOrdinalPotential}(G)$ via negated longest improvement path lengths; (iv)~the Monderer--Shapley characterization theorem (Theorem~2.8), proving that a finite game admits an exact potential if and only if the net payoff change around every 4-cycle of unilateral deviations vanishes; (v)~Rosenthal's theorem (1973) showing that every atomic congestion game with arbitrary rational resource cost functions $c_r : \mathbb{N} \to \mathbb{Q}$ admits an exact Rosenthal potential, enjoys the FIP, and possesses a pure Nash equilibrium (including at every global minimizer of Rosenthal energy); and (vi)~an explicit 4-player, 4-node network routing witness of Braess's paradox in which adding a zero-cost shortcut creates a strictly dominant zigzag route, yields a unique pure Nash equilibrium worsening every player's cost from $7$ to $8$ and raising total social cost from $28$ to $32$ (an exact rational factor of $8/7$), and is strictly Pareto-dominated by a feasible profile of the augmented game. All 28 audited declarations compile under Lean~4.37.1 with exit code~0, zero errors, zero warnings, and only standard Lean axioms (27 depending on \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; and 1 depending on \texttt{propext} and \texttt{Quot.sound}).
\end{abstract}

\noindent\textbf{MSC2020:} 91A10, 91A43.\\
\textbf{Keywords:} potential games, congestion games, Braess's paradox, pure Nash equilibrium, finite improvement property, Monderer--Shapley theorem, Rosenthal potential, Lean~4 formalization.

\section{Introduction}
A central question in non-cooperative game theory is identifying structural classes of finite games that guarantee the existence of pure Nash equilibria \cite{nash1950,nash1951} and the convergence of myopic unilateral improvement dynamics. Monderer and Shapley \cite{monderer1996} unified this landscape through \emph{potential games}, introducing exact, ordinal, and generalized ordinal potentials, characterizing the finite improvement property (FIP) by the existence of a generalized ordinal potential, and characterizing exact potential games by a zero-sum condition over all 4-cycles of unilateral deviations. Earlier, Rosenthal \cite{rosenthal1973} proved that every atomic congestion game admits an exact potential function and therefore possesses a pure Nash equilibrium. Paradoxically, equilibrium existence and convergence do not imply social efficiency: Braess \cite{braess1968,braess2005} demonstrated that adding a zero-cost link to a routing network can make every player strictly worse off at the unique equilibrium, motivating extensive study of the price of anarchy \cite{roughgarden2002}.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{PotentialGames.lean}, namespace \texttt{PotentialGames}, 2{,}391 lines, 108{,}379 bytes). Every definition, lemma, and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library. The complete verification transcript and \texttt{\#print axioms} audit of 28 key declarations are recorded in \texttt{anc/verification.log}.

\section{Exact Rational Numbers and Finite Sums}
\label{sec:rationals}

To carry out exact payoff arithmetic and ratios (such as $32/28 = 8/7$ in Braess's paradox) without floating-point approximation or external libraries, Section~1 of \texttt{PotentialGames.lean} constructs the type \texttt{Q} from scratch as a quotient of raw fractions \texttt{RawQ} consisting of an integer numerator $\mathrm{num} \in \mathbb{Z}$, a natural denominator $\mathrm{den} \in \mathbb{N}$, and a strict positivity proof $0 < \mathrm{den}$. Fractions are identified by cross-multiplication:
\[
(n_1, d_1) \sim (n_2, d_2) \iff n_1 d_2 = n_2 d_1.
\]
The equivalence relation (\texttt{rawQSetoid}) is verified via integer right-cancellation (\texttt{RawQ.equiv\_refl}, \texttt{RawQ.equiv\_symm}, \texttt{RawQ.equiv\_trans}). Operations \texttt{Q.add}, \texttt{Q.neg}, \texttt{Q.sub}, \texttt{Q.mul}, \texttt{Q.inv} (with the total convention $\mathrm{inv}\,0 = 0$), and \texttt{Q.div} are lifted along the quotient after proving congruence with respect to \texttt{RawQ.equiv}. Relations \texttt{Q.le} and \texttt{Q.lt} are similarly defined via cross-multiplication and endowed with \texttt{DecidableEq}, \texttt{DecidableLE}, and \texttt{DecidableLT} instances using \texttt{Quotient.recOnSubsingleton}$_2$.

We establish the full suite of linearly ordered field laws used downstream, including:
\begin{itemize}
\item Abelian group laws under addition (\texttt{Q.add\_comm}, \texttt{Q.add\_assoc}, \texttt{Q.zero\_add}, \texttt{Q.add\_zero}, \texttt{Q.neg\_add\_cancel}, \texttt{Q.add\_neg\_cancel}), subtraction cancellation identities (\texttt{Q.sub\_add\_cancel}, \texttt{Q.add\_sub\_cancel}, \texttt{Q.add\_sub\_cancel\_left}, \texttt{Q.sub\_add\_sub\_cancel}, \texttt{Q.sub\_eq\_sub\_add\_sub}), and additive cancellation.
\item Commutative ring and inverse laws (\texttt{Q.mul\_comm}, \texttt{Q.mul\_assoc}, \texttt{Q.one\_mul}, \texttt{Q.mul\_one}, \texttt{Q.zero\_mul}, \texttt{Q.mul\_inv\_cancel}, \texttt{Q.inv\_mul\_cancel}, \texttt{Q.left\_distrib}, \texttt{Q.right\_distrib}).
\item Linear order and translation invariance (\texttt{Q.le\_refl}, \texttt{Q.le\_trans}, \texttt{Q.le\_antisymm}, \texttt{Q.le\_total}, \texttt{Q.lt\_iff\_le\_and\_ne}, \texttt{Q.not\_lt}, \texttt{Q.not\_le}, \texttt{Q.lt\_trans}, \texttt{Q.add\_le\_add\_left}, \texttt{Q.add\_lt\_add\_left}, \texttt{Q.neg\_lt\_neg\_iff}, \texttt{Q.neg\_le\_neg\_iff}, \texttt{Q.sub\_pos}, \texttt{Q.sub\_nonneg}).
\item Order-preserving embeddings \texttt{Q.ofInt} and \texttt{Q.ofNat} along with exact fraction division \texttt{Q.ofNat\_div\_eq}: for $b > 0$, $\mathrm{ofNat}(a) / \mathrm{ofNat}(b) = \mathrm{mk}(a, b)$.
\end{itemize}

On top of \texttt{Q}, we define recursive finite summation \texttt{finSum} over $\mathrm{Fin}\,n$ and prove congruence (\texttt{finSum\_congr}), zero (\texttt{finSum\_zero}), additivity (\texttt{finSum\_add}), negation (\texttt{finSum\_neg}), subtraction (\texttt{finSum\_sub}), and single-support collapse (\texttt{finSum\_eq\_single}).

\section{Finite Normal-Form Games, Pure Nash Equilibria, and FIP}
\label{sec:games}

\begin{definition}[Finite Normal-Form Game]
A \emph{game} (\texttt{Game}) specifies a player count $n \in \mathbb{N}$, strategy counts $c : \mathrm{Fin}\,n \to \mathbb{N}$ with $c(i) > 0$ for every $i$ (\texttt{strat\_pos}), and a payoff map $u : \mathrm{Fin}\,n \to \mathrm{Profile}(G) \to \mathbb{Q}$, where $\mathrm{Profile}(G) = \prod_{j : \mathrm{Fin}\,n} \mathrm{Fin}(c(j))$.
\end{definition}

For a profile $s$, player $i$, and strategy $a \in \mathrm{Fin}(c(i))$, unilateral deviation $s.\mathrm{update}\,i\,a$ replaces player $i$'s entry while leaving all other coordinates fixed. We prove the standard algebraic update identities: \texttt{update\_self}, \texttt{update\_ne}, \texttt{update\_same}, \texttt{update\_override}, and disjoint commutation \texttt{Profile.update\_comm} (for $i \neq j$, $(s[i \mapsto a])[j \mapsto b] = (s[j \mapsto b])[i \mapsto a]$).

We formalize:
\begin{itemize}
\item \emph{Pure Nash equilibrium} (\texttt{IsPureNash G s}): $\forall i, a,\; u_i(s[i \mapsto a]) \le u_i(s)$.
\item \emph{Best response} (\texttt{IsBestResponse G s i a}): $\forall b,\; u_i(s[i \mapsto b]) \le u_i(s[i \mapsto a])$, together with \texttt{isPureNash\_iff\_all\_bestResponse}.
\item \emph{Strict unilateral improving steps} (\texttt{IsImprovingStep G s t}) and \emph{best-response improving steps} (\texttt{IsBestResponseStep G s t}), proving \texttt{isImprovingStep\_of\_isBestResponseStep} and \texttt{isPureNash\_iff\_no\_improvingStep}.
\item \emph{Length-indexed improvement paths} (\texttt{ImpPath G s t k}), \emph{acyclicity} (\texttt{NoImprovementCycle G}: no positive-length cycle $s \to^+ s$), and the \emph{Finite Improvement Property} (\texttt{HasFIP G} / \texttt{NoInfiniteImprovementPath G}: no infinite sequence of strict improving steps).
\end{itemize}

By recursion on the number of players, \texttt{allProfiles G} constructs an explicit finite list containing every strategy profile of $G$ (\texttt{mem\_allProfiles}, \texttt{allProfiles\_ne\_nil}). Combining this with a general list pigeonhole lemma (\texttt{exists\_dup\_of\_subset\_length\_gt}) yields three structural theorems:

\begin{theorem}[Path Bound and Acyclicity Characterization of FIP]
\label{thm:fip-cycle}
For any finite game $G$:
\begin{enumerate}
\item (\texttt{bounded\_impPath\_of\_noCycle}) If \texttt{NoImprovementCycle G}, then every improvement path $\mathrm{ImpPath}\,G\,s\,t\,k$ satisfies $k < |\mathrm{allProfiles}\,G|$.
\item (\texttt{hasFIP\_iff\_noImprovementCycle}) $\mathrm{HasFIP}\,G \iff \mathrm{NoImprovementCycle}\,G$.
\item (\texttt{exists\_pureNash\_of\_hasFIP}) If \texttt{HasFIP G}, then $G$ admits at least one pure Nash equilibrium.
\end{enumerate}
\end{theorem}

The forward direction of (2) wraps any positive-length cycle $s = L_0 \to \cdots \to L_k = s$ into a periodic infinite improvement path $m \mapsto L_{m \bmod k}$; the converse applies pigeonhole to the first $|\mathrm{allProfiles}\,G| + 1$ entries of any putative infinite improvement path. Statement (3) follows by classical contradiction: if no pure Nash equilibrium exists, \texttt{Classical.choose} selects an improving step from every profile and generates an infinite improvement path. We also prove \texttt{exists\_max\_on\_list} and \texttt{exists\_min\_on\_list} for any function into \texttt{Q} over a nonempty finite list.

\section{Potential Games and the Monderer--Shapley Equivalences}
\label{sec:potential}

Following Monderer and Shapley \cite{monderer1996}, Section~3 defines three nested classes of potential functions $\Phi : \mathrm{Profile}(G) \to \mathbb{Q}$:
\begin{align*}
\text{Exact (\texttt{IsExactPotential}):} &\quad \forall s, i, a,\; u_i(s[i \mapsto a]) - u_i(s) = \Phi(s[i \mapsto a]) - \Phi(s), \\
\text{Ordinal (\texttt{IsOrdinalPotential}):} &\quad \forall s, i, a,\; u_i(s) < u_i(s[i \mapsto a]) \iff \Phi(s) < \Phi(s[i \mapsto a]), \\
\text{Gen.\ Ordinal (\texttt{IsGenOrdinalPotential}):} &\quad \forall s, i, a,\; u_i(s) < u_i(s[i \mapsto a]) \implies \Phi(s) < \Phi(s[i \mapsto a]).
\end{align*}
We verify the strict hierarchy $\text{exact} \implies \text{ordinal} \implies \text{generalized ordinal}$ (\texttt{IsExactPotential.toOrdinal}, \texttt{IsOrdinalPotential.toGenOrdinal}, \texttt{HasExactPotential.toGenOrdinal}).

Using the prefix interpolation profile $\mathrm{prefixProfile}\,s_0\,s\,k$ (which agrees with $s$ on coordinates $j < k$ and with $s_0$ on coordinates $j \ge k$), we prove uniqueness of exact potentials up to an additive constant:

\begin{theorem}[Uniqueness of Exact Potentials]
(\texttt{exactPotential\_unique\_up\_to\_const}) If $\Phi_1$ and $\Phi_2$ are both exact potentials for $G$, then there exists $c \in \mathbb{Q}$ such that $\Phi_1(s) = \Phi_2(s) + c$ for every profile $s$.
\end{theorem}

Every global maximizer of a generalized ordinal (hence also exact) potential is a pure Nash equilibrium (\texttt{isPureNash\_of\_genOrdinalPotential\_max}, \texttt{isPureNash\_of\_exactPotential\_max}), guaranteeing equilibrium existence over \texttt{allProfiles G} (\texttt{exists\_pureNash\_of\_hasGenOrdinalPotential}, \texttt{exists\_pureNash\_of\_hasExactPotential}). Moreover, a generalized ordinal potential strictly increases along any positive-length improvement path (\texttt{ImpPath.genOrdinal\_lt}), ruling out cycles (\texttt{IsGenOrdinalPotential.noImprovementCycle}) and establishing FIP (\texttt{IsGenOrdinalPotential.hasFIP}).

Conversely, given \texttt{HasFIP G}, Theorem~\ref{thm:fip-cycle}(1)--(2) implies that the length of improvement paths starting at any profile $s$ is bounded by $|\mathrm{allProfiles}\,G|$. Using a bounded natural-number maximum lemma (\texttt{exists\_max\_nat}), define $L(s)$ to be the maximum $k$ for which there exists $t$ with $\mathrm{ImpPath}\,G\,s\,t\,k$, and set $\Psi(s) = -\mathrm{ofNat}(L(s))$. Any strict improving step $s \to s[i \mapsto a]$ prepends onto a longest path from $s[i \mapsto a]$, forcing $L(s[i \mapsto a]) + 1 \le L(s)$ and hence $\Psi(s) < \Psi(s[i \mapsto a])$ (\texttt{HasFIP.hasGenOrdinalPotential}). This yields:

\begin{theorem}[FIP--Potential Equivalence]
(\texttt{hasFIP\_iff\_hasGenOrdinalPotential}) For every finite normal-form game $G$,
\[
\mathrm{HasFIP}(G) \iff \mathrm{HasGenOrdinalPotential}(G).
\]
\end{theorem}

\section{Monderer--Shapley Characterization Theorem (Theorem~2.8)}
\label{sec:ms28}

For a profile $s$, players $i, j$, and target strategies $a \in \mathrm{Fin}(c(i))$, $b \in \mathrm{Fin}(c(j))$, let $s_1 = s[i \mapsto a]$, $s_2 = s_1[j \mapsto b]$, and $s_3 = s[j \mapsto b]$. We define the 4-cycle payoff sum (\texttt{fourCycleDiff}):
\[
\Delta_4(s; i, j; a, b)
= \bigl(u_i(s_1) - u_i(s)\bigr)
+ \bigl(u_j(s_2) - u_j(s_1)\bigr)
+ \bigl(u_i(s_3) - u_i(s_2)\bigr)
+ \bigl(u_j(s) - u_j(s_3)\bigr),
\]
and the condition \texttt{ZeroFourCycle G}: $\Delta_4(s; i, j; a, b) = 0$ whenever $i \neq j$.

\begin{theorem}[Monderer--Shapley Characterization, Theorem~2.8]
(\texttt{hasExactPotential\_iff\_zeroFourCycle}) A finite normal-form game $G$ admits an exact potential if and only if \texttt{ZeroFourCycle G} holds.
\end{theorem}
\begin{proof}[Proof outline]
For the forward direction (\texttt{IsExactPotential.zeroFourCycle}), substituting the exact potential identity into all four terms and applying \texttt{Profile.update\_comm} telescopes the sum directly to $0$.

For the converse (\texttt{isExactPotential\_canonical\_of\_zeroFourCycle}), fix a base profile $s_0$ (guaranteed nonempty by \texttt{strat\_pos}) and define the canonical path potential by integrating unilateral deviations coordinate-by-coordinate:
\[
\Phi(s) = \sum_{k=0}^{n-1} \Bigl(u_k\bigl(\mathrm{prefixProfile}\,s_0\,s\,(k+1)\bigr) - u_k\bigl(\mathrm{prefixProfile}\,s_0\,s\,k\bigr)\Bigr).
\]
To verify $u_i(s[i \mapsto a]) - u_i(s) = \Phi(s[i \mapsto a]) - \Phi(s)$, we prove by induction on $m > i$ that the partial sum of $\Phi$-differences over $k < m$ equals
\[
u_i\bigl(\mathrm{prefixProfile}\,s_0\,(s[i \mapsto a])\,m\bigr) - u_i\bigl(\mathrm{prefixProfile}\,s_0\,s\,m\bigr).
\]
For $k < i$, the prefix profiles are unchanged by updating coordinate $i$ (\texttt{prefixProfile\_update\_lt}); the base case $m = i + 1$ collapses to the single term $k = i$ via \texttt{finSum\_eq\_single}. In the inductive step from $m$ to $m + 1$ (with $m > i$), the condition $\Delta_4(\mathrm{prefixProfile}\,s_0\,s\,m;\, i, m;\, a, s_m) = 0$ rearranges the $m$-th coordinate difference to advance the player-$i$ difference from prefix $m$ to prefix $m + 1$. Setting $m = n$ and applying \texttt{prefixProfile\_full} completes the proof.
\end{proof}

\section{Rosenthal's Congestion Games}
\label{sec:congestion}

\begin{definition}[Atomic Congestion Game]
A \emph{congestion game} (\texttt{CongestionGame}) consists of $n$ players, $R$ resources, nonempty finite strategy sets $c(i) > 0$, a Boolean incidence relation $\mathrm{uses}(i, a, r) \in \mathbb{B}$, and arbitrary rational cost functions $c_r : \mathbb{N} \to \mathbb{Q}$. For any profile $s$, the congestion (load) on resource $r$ is
\[
n_r(s) = \bigl|\{i \in \mathrm{Fin}\,n : \mathrm{uses}(i, s_i, r) = \mathrm{true}\}\bigr|,
\]
implemented recursively by \texttt{countUsing}. Player $i$'s cost is
\[
\mathrm{playerCost}_i(s) = \sum_{r : \mathrm{Fin}\,R} \mathbf{1}_{\mathrm{uses}(i, s_i, r)}\, c_r(n_r(s)),
\]
the total social cost is $\mathrm{socialCost}(s) = \sum_{i : \mathrm{Fin}\,n} \mathrm{playerCost}_i(s)$, and the induced normal-form game (\texttt{CongestionGame.toGame}) assigns payoff $u_i(s) = -\mathrm{playerCost}_i(s)$.
\end{definition}

Define the partial sum $\mathrm{natSum}(f, k) = \sum_{t=1}^{k} f(t)$, Rosenthal's energy function
\[
E(s) = \sum_{r : \mathrm{Fin}\,R} \mathrm{natSum}\bigl(c_r, n_r(s)\bigr),
\]
and Rosenthal's potential $\Phi_R(s) = -E(s)$. Using the exact load-conservation identity (\texttt{countUsing\_update\_add} and \texttt{CongestionGame.congestion\_update\_add}),
\[
n_r(s[i \mapsto a]) + \mathbf{1}_{\mathrm{uses}(i, s_i, r)} = n_r(s) + \mathbf{1}_{\mathrm{uses}(i, a, r)},
\]
a four-way case split on the Booleans $\mathrm{uses}(i, s_i, r)$ and $\mathrm{uses}(i, a, r)$ proves the per-resource identity (\texttt{rosenthal\_resource\_diff}):
\[
\mathrm{natSum}(c_r, n_r(s[i \mapsto a])) - \mathrm{natSum}(c_r, n_r(s))
= \mathbf{1}_{\mathrm{uses}(i, a, r)}\, c_r(n_r(s[i \mapsto a])) - \mathbf{1}_{\mathrm{uses}(i, s_i, r)}\, c_r(n_r(s)).
\]
Summing over all resources $r$ yields Rosenthal's theorem \cite{rosenthal1973}:

\begin{theorem}[Rosenthal's Theorem]
For every atomic congestion game $C$:
\begin{enumerate}
\item (\texttt{isExactPotential\_rosenthal}) $\Phi_R$ is an exact potential for $C.\mathrm{toGame}$.
\item (\texttt{congestionGame\_hasExactPotential}, \texttt{congestionGame\_hasFIP}) $C.\mathrm{toGame}$ is an exact potential game and has the FIP.
\item (\texttt{congestionGame\_exists\_pureNash}) $C.\mathrm{toGame}$ possesses at least one pure Nash equilibrium.
\item (\texttt{isPureNash\_of\_rosenthalEnergy\_min}) Any global minimizer of Rosenthal's energy $E$ is a pure Nash equilibrium.
\end{enumerate}
\end{theorem}

\section{Explicit Witness of Braess's Paradox}
\label{sec:braess}

To demonstrate that equilibrium existence in exact potential games does not prevent severe inefficiency---and that adding a zero-cost edge can strictly harm every player---Section~6 formalizes an explicit 4-player, 4-node atomic routing network (vertices $S, A, B, T$).

\begin{table}[h]
\centering
\caption{Edge resources and latency cost functions in the Braess's paradox witness.}
\label{tab:braess-edges}
\begin{tabular}{@{}clll@{}}
\toprule
Resource & Directed edge & Cost $c_r(k)$ & Included in \\
\midrule
0 & $S \to A$ & $k$ & \texttt{braessBase}, \texttt{braessAug} \\
1 & $A \to T$ & $5$ & \texttt{braessBase}, \texttt{braessAug} \\
2 & $S \to B$ & $5$ & \texttt{braessBase}, \texttt{braessAug} \\
3 & $B \to T$ & $k$ & \texttt{braessBase}, \texttt{braessAug} \\
4 & $A \to B$ & $0$ & \texttt{braessAug} only \\
\bottomrule
\end{tabular}
\end{table}

In the base game \texttt{braessBase}, each of the 4 players chooses between strategy~0 ($S \to A \to T$, edges $\{0, 1\}$) and strategy~1 ($S \to B \to T$, edges $\{2, 3\}$). In the augmented game \texttt{braessAug}, each player gains strategy~2, the zigzag shortcut $S \to A \to B \to T$ (edges $\{0, 4, 3\}$). We define three explicit profiles:
\begin{itemize}
\item \texttt{braessBaseEq} $= (0, 0, 1, 1)$ in \texttt{braessBase},
\item \texttt{braessAugOpt} $= (0, 0, 1, 1)$ viewed as a feasible profile in \texttt{braessAug},
\item \texttt{braessAugEq} $= (2, 2, 2, 2)$ in \texttt{braessAug}.
\end{itemize}

In \texttt{braessBase}, the loads on edges~0 and~3 always sum to $4$ (\texttt{braessBase\_cong\_sum}). If either edge carries load $\ge 3$, a player on that edge pays at least $3 + 5 = 8$ while switching to the opposite path reduces her cost to at most $2 + 5 = 7$. Thus every pure Nash equilibrium of \texttt{braessBase} has balanced load $(2, 2)$ (\texttt{braessBase\_all\_nash\_balanced}), giving every player cost $7$ and social cost $28$ (\texttt{braessBase\_all\_nash\_playerCost}, \texttt{braessBase\_all\_nash\_socialCost}), and \texttt{braessBaseEq} is such an equilibrium (\texttt{braessBaseEq\_isPureNash}).

In \texttt{braessAug}, the load on every resource is at most $4$ (\texttt{braessAug\_cong\_le\_four}). For any player currently choosing strategy~0 (cost $k_0 + 5$) or strategy~1 (cost $5 + k_3$), switching to the shortcut strategy~2 keeps her shared edge load unchanged and uses the other congestible edge at load at most $4 < 5$, strictly reducing her cost (\texttt{braessAug\_shortcut\_strictly\_improves}). Consequently, strategy~2 is strictly dominant, \texttt{braessAugEq} is a pure Nash equilibrium (\texttt{braessAugEq\_isPureNash}), and it is the \emph{unique} pure Nash equilibrium of \texttt{braessAug} (\texttt{braessAug\_unique\_pureNash}). Combining these facts yields:

\begin{theorem}[Braess's Paradox]
(\texttt{braess\_paradox}) The following hold simultaneously:
\begin{enumerate}
\item Both \texttt{braessBase.toGame} and \texttt{braessAug.toGame} are exact potential games (hence have the FIP and possess pure Nash equilibria).
\item \texttt{braessBaseEq} is a pure Nash equilibrium of \texttt{braessBase.toGame}, and every pure Nash equilibrium of \texttt{braessBase.toGame} assigns every player cost $7$ and total social cost $28$.
\item \texttt{braessAugEq} is the unique pure Nash equilibrium of \texttt{braessAug.toGame}, assigning every player cost $8$ and total social cost $32$.
\item The exact rational ratio of augmented to base equilibrium social cost is
\[
\frac{\mathrm{braessAug.socialCost}(\mathrm{braessAugEq})}{\mathrm{braessBase.socialCost}(\mathrm{braessBaseEq})}
= \frac{32}{28} = \frac{8}{7}.
\]
\item Every player is strictly better off at the feasible profile \texttt{braessAugOpt} than at the unique equilibrium \texttt{braessAugEq}: $\mathrm{playerCost}_i(\mathrm{braessAugOpt}) = 7 < 8 = \mathrm{playerCost}_i(\mathrm{braessAugEq})$.
\end{enumerate}
\end{theorem}

\section{Verification and Axiom Audit}
\label{sec:verification}

The file \texttt{PotentialGames.lean} (2{,}391 lines, 108{,}379 bytes) contains zero \texttt{import} statements and no occurrences of \texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide}, or \texttt{unsafe} in executable code or proofs. It compiles directly under \texttt{lean PotentialGames.lean} with Lean~4.37.1 (\texttt{arm64-apple-darwin24.6.0}, commit \texttt{6be762c4573d467cf3159beda61a8e74cc269a36}, Release), producing exit code~0, zero errors, and zero warnings.

Table~\ref{tab:axioms} summarizes the \texttt{\#print axioms} audit recorded verbatim in \texttt{anc/verification.log} (UTC timestamp \texttt{2026-12-28T03:26:33Z}). Of the 28 audited declarations, 27 depend only on the three standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, and 1 (\texttt{PotentialGames.Profile.update\_comm}) depends only on \texttt{propext} and \texttt{Quot.sound}.

\begin{table}[h]
\centering
\caption{Axiom dependencies of the 28 audited declarations in \texttt{PotentialGames.lean} (from \texttt{anc/verification.log}). Abbreviations: \texttt{P} = \texttt{propext}, \texttt{C} = \texttt{Classical.choice}, \texttt{Q} = \texttt{Quot.sound}.}
\label{tab:axioms}
\small
\begin{tabular}{@{}lc@{}}
\toprule
Declaration (in namespace \texttt{PotentialGames}) & Axioms \\
\midrule
\texttt{Q.add\_assoc} & \texttt{P, C, Q} \\
\texttt{Q.mul\_inv\_cancel} & \texttt{P, C, Q} \\
\texttt{Q.left\_distrib} & \texttt{P, C, Q} \\
\texttt{Q.le\_trans} & \texttt{P, C, Q} \\
\texttt{Q.add\_le\_add\_left} & \texttt{P, C, Q} \\
\texttt{Q.ofNat\_div\_eq} & \texttt{P, C, Q} \\
\texttt{finSum\_sub} & \texttt{P, C, Q} \\
\texttt{Profile.update\_comm} & \texttt{P, Q} \\
\texttt{isPureNash\_iff\_all\_bestResponse} & \texttt{P, C, Q} \\
\texttt{isPureNash\_iff\_no\_improvingStep} & \texttt{P, C, Q} \\
\texttt{mem\_allProfiles} & \texttt{P, C, Q} \\
\texttt{bounded\_impPath\_of\_noCycle} & \texttt{P, C, Q} \\
\texttt{hasFIP\_iff\_noImprovementCycle} & \texttt{P, C, Q} \\
\texttt{exists\_pureNash\_of\_hasFIP} & \texttt{P, C, Q} \\
\texttt{IsExactPotential.toOrdinal} & \texttt{P, C, Q} \\
\texttt{exactPotential\_unique\_up\_to\_const} & \texttt{P, C, Q} \\
\texttt{IsGenOrdinalPotential.hasFIP} & \texttt{P, C, Q} \\
\texttt{exists\_pureNash\_of\_hasGenOrdinalPotential} & \texttt{P, C, Q} \\
\texttt{hasFIP\_iff\_hasGenOrdinalPotential} & \texttt{P, C, Q} \\
\texttt{IsExactPotential.zeroFourCycle} & \texttt{P, C, Q} \\
\texttt{hasExactPotential\_iff\_zeroFourCycle} & \texttt{P, C, Q} \\
\texttt{isExactPotential\_rosenthal} & \texttt{P, C, Q} \\
\texttt{congestionGame\_exists\_pureNash} & \texttt{P, C, Q} \\
\texttt{isPureNash\_of\_rosenthalEnergy\_min} & \texttt{P, C, Q} \\
\texttt{braessBase\_all\_nash\_balanced} & \texttt{P, C, Q} \\
\texttt{braessBaseEq\_isPureNash} & \texttt{P, C, Q} \\
\texttt{braessAug\_unique\_pureNash} & \texttt{P, C, Q} \\
\texttt{braess\_paradox} & \texttt{P, C, Q} \\
\bottomrule
\end{tabular}
\end{table}

\section*{AI Disclosure}
This formalization and accompanying manuscript were generated with the assistance of Google Gemini (Antigravity) and mechanically verified by the Lean~4.37.1 proof assistant (Lean FRO). No human author is claimed; Jaden Wong acts as submitting contributor and sponsor. All formal proofs were checked end-to-end by the Lean~4.37.1 kernel with zero \texttt{sorry}s, zero warnings, zero errors, and only standard Lean axioms as logged in \texttt{anc/verification.log}. The LaTeX manuscript was written to reflect the verified formal statements and compiled with Tectonic to confirm pdfLaTeX compatibility.


\begin{thebibliography}{9}

\bibitem{braess1968}
D.~Braess.
\newblock {\"U}ber ein Paradoxon aus der Verkehrsplanung.
\newblock \emph{Unternehmensforschung}, 12(1):258--268, 1968.

\bibitem{braess2005}
D.~Braess, A.~Nagurney, and T.~Wakolbinger.
\newblock On a paradox of traffic planning.
\newblock \emph{Transportation Science}, 39(4):446--450, 2005.

\bibitem{monderer1996}
D.~Monderer and L.~S.~Shapley.
\newblock Potential games.
\newblock \emph{Games and Economic Behavior}, 14(1):124--143, 1996.

\bibitem{moura2021}
L.~de~Moura and S.~Ullrich.
\newblock The {Lean}~4 theorem prover and programming language.
\newblock In \emph{Automated Deduction -- CADE 28}, LNCS 12699, pages 625--635. Springer, 2021.

\bibitem{nash1950}
J.~F.~Nash.
\newblock Equilibrium points in $n$-person games.
\newblock \emph{Proceedings of the National Academy of Sciences}, 36(1):48--49, 1950.

\bibitem{nash1951}
J.~Nash.
\newblock Non-cooperative games.
\newblock \emph{Annals of Mathematics}, 54(2):286--295, 1951.

\bibitem{rosenthal1973}
R.~W.~Rosenthal.
\newblock A class of games possessing pure-strategy {Nash} equilibria.
\newblock \emph{International Journal of Game Theory}, 2(1):65--67, 1973.

\bibitem{roughgarden2002}
T.~Roughgarden and {\'E}.~Tardos.
\newblock How bad is selfish routing?
\newblock \emph{Journal of the ACM}, 49(2):236--259, 2002.

\end{thebibliography}
\end{document}